\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{color}
\definecolor{ink}{rgb}{0.08,0.26,0.33}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={Sharp perimeter bounds for metric tours with a bounded number of sites}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cut}{\delta}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp perimeter bounds for metric tours\\[3pt] with a bounded number of sites\par}
\medskip
{\normalsize Lukas Koebis and Mack Grenfell\par}
\smallskip
{\small 17 December 2026}
\end{center}
\begin{abstract}
How large can the sum of pairwise distances in a closed metric tour be if both its perimeter and the number of distinct sites are bounded? We normalize by twice the largest mean distance of two independent samples from a common law on the sites. We determine the sharp bound for every tour length, site limit and feasible perimeter budget. For odd tours the answer also gives the exact maximum for every nonnegative perimeter penalty. The penalty one case concerns odd cycle complements. For odd $n\ge5$ the optimum then increases at each odd site limit and stays fixed at the next even limit. Five sites are necessary and sufficient to exceed the sharp CAT(0) bound. We classify the maximizers for odd site limits in the interior penalty range and prove a strict gap under Ptolemy's inequality.
\end{abstract}

\section{A perimeter budget}
For $n\ge2$, let $(x_i)_{i\in\ZZ/n\ZZ}$ be a nonconstant cyclic list in a metric space. Its distinct values are called sites. Write $d_{ij}=d(x_i,x_j)$ and
\[
 D=\sum_{i<j}d_{ij},\qquad S=\sum_i d_{i,i+1},\qquad
 C=\max_{\lambda_i\ge0,\ \sum_i\lambda_i=1}4\sum_{i<j}\lambda_i\lambda_j d_{ij}.
\]
Thus $C$ depends only on the sites, since the mass at each site can be split among all its occurrences. For an integer $2\le r\le n$ let $F_{n,r}(s)$ be the supremum of $D/C$ on at most $r$ sites subject to $S/C\le s$. We will see that $s\ge2$ is necessary and sufficient. Put $H=\lfloor n^2/4\rfloor$.

\begin{theorem}\label{budget}
For $s\ge2$, if $n$ is even or $r=2$, then $F_{n,r}(s)=H$. Otherwise write $n=2m+1$, $k=\lfloor(r-1)/2\rfloor$, $K=k(n-k)$ and $v_*=1/(n-2k)$. For $0\le v\le v_*$ define
\[
 h=\frac{v}{1+2kv},\qquad
 s(v)=2+\frac{v}{k(1+2kv+v^2)} .
\]
Then $s(v)$ increases strictly, and all maxima are attained, with
\[
 \boxed{\displaystyle F_{n,r}(s(v))=\frac{2kH+Kv}{2k+v-h},\qquad
 F_{n,r}(s)=\frac{n^2}{4}\ \text{for }s\ge s(v_*).}
\]
\end{theorem}

Two familiar estimates are $D\le HS/2$ and $D\le n^2 C/4$. The first follows by routing each pair around the shorter arc in label count, splitting ties equally. Symmetry gives load $H/2$ on each side. See also Dumitrescu~\cite[Theorems~2 and~5]{dum} and Tomar~\cite[Proposition~8.11]{tomar}. The second follows by taking uniform label masses. At $k=m$ these bounds give the whole curve. At $k<m$ there is a curved portion where both estimates are strict.

\newpage
\section{The penalty formulation}
For $\alpha\ge0$ let $P_{n,r}(\alpha)$ be the maximum of $(D-\alpha S)/C$ on at most $r$ sites. In the odd case use the notation of Theorem~\ref{budget} and put $c_u=u(n-u)-2\alpha$, $T=c_m=H-2\alpha$. A cut metric separating $u$ consecutive labels from the others contributes $c_u$ to $D-\alpha S$.

\begin{theorem}\label{main}
For $n$ even or $r=2$ the answer is $H-2\alpha$. For $n$ odd and $r\ge3$ it is $n^2/4$ at zero and $T$ for $\alpha\ge K/2$. In the range $0<\alpha<K/2$ it is the unique $R\in(T,T+1/4)$ satisfying
\begin{equation}\label{root}
  2k\sqrt{R-T}+\sqrt{R-c_k}=\sqrt R .
\end{equation}
In this open range a positive sum of cut metrics attains the maximum. For $r=2k+1$ the maximizing list is unique up to scaling, cyclic order symmetries and isometry of the sites.
\end{theorem}

The proof proceeds from Theorem~\ref{main} to Theorem~\ref{budget}. We first construct a sampling law controlling every interval cut. Its existence reduces to checking closed walks through the boundaries between constant blocks. A walk with one backward step requires a separate construction. The extremal metrics then give every point of the budget curve.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(365,183)
\small
\put(38.00,20.00){\makebox(0,0)[r]{$12.00$}}
\put(42.00,20.00){{\color[gray]{.86}\line(1,0){285}}}
\put(38.00,46.00){\makebox(0,0)[r]{$12.05$}}
\put(42.00,46.00){{\color[gray]{.86}\line(1,0){285}}}
\put(38.00,72.00){\makebox(0,0)[r]{$12.10$}}
\put(42.00,72.00){{\color[gray]{.86}\line(1,0){285}}}
\put(38.00,98.00){\makebox(0,0)[r]{$12.15$}}
\put(42.00,98.00){{\color[gray]{.86}\line(1,0){285}}}
\put(38.00,124.00){\makebox(0,0)[r]{$12.20$}}
\put(42.00,124.00){{\color[gray]{.86}\line(1,0){285}}}
\put(38.00,150.00){\makebox(0,0)[r]{$12.25$}}
\put(42.00,150.00){{\color[gray]{.86}\line(1,0){285}}}
\put(42.00,15.00){\makebox(0,0)[t]{$2.00$}}
\put(42.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(99.00,15.00){\makebox(0,0)[t]{$2.03$}}
\put(99.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(156.00,15.00){\makebox(0,0)[t]{$2.06$}}
\put(156.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(213.00,15.00){\makebox(0,0)[t]{$2.09$}}
\put(213.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(270.00,15.00){\makebox(0,0)[t]{$2.12$}}
\put(270.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(327.00,15.00){\makebox(0,0)[t]{$2.15$}}
\put(327.00,20.00){{\color[gray]{.90}\line(0,1){130}}}
\put(42.00,20.00){\line(1,0){285}}
\put(42.00,20.00){\line(0,1){130}}
\put(42.00,165.00){\makebox(0,0)[l]{$D/C$}}
\put(341.00,20.00){\makebox(0,0)[l]{$s$}}
{\color[rgb]{.65,.25,.08}\linethickness{1.15pt}
\qbezier[120](42.00,20.00)(60.99,35.58)(78.52,48.79)
\qbezier[120](78.52,48.79)(96.06,62.00)(112.27,73.08)
\qbezier[120](112.27,73.08)(128.47,84.15)(143.46,93.31)
\qbezier[120](143.46,93.31)(158.45,102.46)(172.32,109.88)
\qbezier[120](172.32,109.88)(186.18,117.29)(199.02,123.14)
\qbezier[120](199.02,123.14)(211.87,128.99)(223.76,133.42)
\qbezier[120](223.76,133.42)(235.66,137.85)(246.68,141.00)
\qbezier[120](246.68,141.00)(257.70,144.15)(267.92,146.14)
\qbezier[120](267.92,146.14)(278.14,148.13)(287.62,149.07)
\qbezier[120](287.62,149.07)(297.10,150.01)(305.89,150.00)
\put(305.89,150.00){\circle*{4}}
\put(202.00,82.00){\makebox(0,0){$r=3,4$}}
}
{\color[rgb]{.05,.37,.38}\linethickness{1.15pt}
\qbezier[120](42.00,20.00)(57.72,41.48)(69.91,57.18)
\qbezier[120](69.91,57.18)(82.13,72.92)(91.83,84.55)
\qbezier[120](91.83,84.55)(101.53,96.20)(109.38,104.82)
\qbezier[120](109.38,104.82)(117.23,113.47)(123.66,119.83)
\qbezier[120](123.66,119.83)(130.10,126.20)(135.44,130.82)
\qbezier[120](135.44,130.82)(140.79,135.45)(145.26,138.70)
\qbezier[120](145.26,138.70)(149.74,141.95)(153.51,144.11)
\qbezier[120](153.51,144.11)(157.29,146.28)(160.50,147.57)
\qbezier[120](160.50,147.57)(163.71,148.86)(166.45,149.43)
\qbezier[120](166.45,149.43)(169.20,150.01)(171.55,150.00)
\put(171.55,150.00){\circle*{4}}
\put(140.00,111.00){\makebox(0,0){$r=5,6$}}
}
{\color[rgb]{.15,.21,.52}\linethickness{1.15pt}
\qbezier[120](42.00,20.00)(70.96,67.55)(81.34,84.60)
\qbezier[120](81.34,84.60)(92.89,103.56)(98.55,112.86)
\qbezier[120](98.55,112.86)(104.43,122.52)(107.74,127.96)
\qbezier[120](107.74,127.96)(111.12,133.51)(113.16,136.85)
\qbezier[120](113.16,136.85)(115.22,140.24)(116.51,142.35)
\qbezier[120](116.51,142.35)(117.81,144.48)(118.61,145.81)
\qbezier[120](118.61,145.81)(119.43,147.14)(119.91,147.94)
\qbezier[120](119.91,147.94)(120.41,148.75)(120.67,149.19)
\qbezier[120](120.67,149.19)(120.95,149.64)(121.06,149.82)
\qbezier[120](121.06,149.82)(121.17,150.00)(121.17,150.00)
\put(121.17,150.00){\circle*{4}}
\put(67.00,122.00){\makebox(0,0){$r=7$}}
}
\put(121.17,150.00){\line(1,0){205.83}}
\end{picture}

\parbox{.93\linewidth}{\small\textbf{Seven labels.} The dots mark the least perimeter budgets attaining $49/4$. Reaching this value on three or four sites requires $s=2+5/36$. With all seven sites available, $s=2+1/24$ suffices.}
\end{center}

\paragraph{Odd cycle complements.}
At $\alpha=1$ the numerator counts nonconsecutive pairs. This is a metric relaxation from work on graph tensors by Zhou~\cite{zhou} and Tomar~\cite{tomar}. For $m\ge2$, substitution gives Tomar's three-class and unrestricted values~\cite[Propositions~8.10 and~8.11]{tomar},
\[
 P_{n,3}(1)=\frac{(m-1)(2m+3)^2}{4(m+1)},\qquad
 P_{n,n}(1)=\frac{n^2(H-2)}{4H}.
\]
Every three-point metric is a tripod metric. Grenfell~\cite[Theorem~1]{grenfell} gives the first value for all CAT(0) lists. For odd $n\ge5$, the metric optimum at penalty one increases at every odd site limit and stays constant at the next even limit. Five is therefore the least number of sites that can exceed the CAT(0) value for $m\ge2$. We make no claim about tensor ranks.

\newpage
\section{The cut estimate and the endpoint cases}
Order the sites by first occurrence and group all copies of each into one block in that order. This preserves the all-pairs sum and $C$, since any law on the sites can be distributed over the labels. The tour length cannot increase by the triangle inequality, so $D-\alpha S$ cannot decrease.

For a grouped list let $w_i$ be the successive block lengths and $d_{ij}$ now the site distances. For a cyclic interval $I$ of sites write $w(I)=\sum_{i\in I}w_i$, and likewise for other vectors. We use only nonempty proper intervals.

\begin{lemma}\label{tour}
Let $R\ge0$. Suppose $p$ is a probability vector on the sites with
\begin{align}
 4R p_i p_j&\le w_iw_j &&(i\ne j),\label{prod}\\
 4R p(I)(1-p(I))&\ge c_{w(I)} &&\text{for every interval }I.\label{arc}
\end{align}
Then $D-\alpha S\le RC$. If $\alpha>0$ and \eqref{arc} is always strict, then $D-\alpha S<RC$.
\end{lemma}
\begin{proof}
Put $B_{ij}=w_iw_j-4R p_ip_j\ge0$ for $i\ne j$. Place the sites on a circle of circumference $S$ equal to the tour length, spaced by successive tour distances. The shorter circular distance $\rho_{ij}$ dominates $d_{ij}$. For a semicircle starting at $u$, let $I_u$ denote the sites in it. Its cut metric $\cut_{I_u}$ is one on separated pairs and zero otherwise. Then
\[
 \rho_{ij}=\tfrac12\int_0^S\cut_{I_u}(i,j)\,du,\qquad
 \sum_{i<j}B_{ij}d_{ij}\le\sum_{i<j}B_{ij}\rho_{ij}\le \alpha S .
\]
Indeed the separating starts have length $2\rho_{ij}$, and \eqref{arc} bounds each cut sum of $B$ by $2\alpha$. An empty or full cut has sum zero. Subtracting $\alpha S$ gives the claim, including strictness.
\end{proof}

\paragraph{Basic bounds.}
Each cut has sampling objective at most one, since $4u(1-u)\le1$ on $[0,1]$. The same integral gives $C\le S/2$ for any list. Two constant blocks with sizes as equal as possible give $S/C=2$ and $D/C=H$. This proves both theorems for even $n$ by uniform sampling, and for two sites since then $D/C\le H$.

\paragraph{Reduction to the open penalty range.}
The function $P_{n,r}$, initially interpreted as a supremum, is continuous since $S/C\le n$ by testing a law on each pair. Maxima exist by compactness after normalizing $C=1$ and allowing coincident labels. In particular the condition of at most $r$ sites is a finite union of closed conditions indexed by partitions.

For odd $n$ and $r\ge3$, the difference of the left and right sides of \eqref{root} is strictly increasing in $R\ge T$. In the open penalty range it is negative at $T$ because $c_k>0$, and positive at $T+1/4$ because the left side there is $n/2$. By continuity and uniqueness, the root tends to $n^2/4$ at $\alpha=0$ and to $T$ at $\alpha=K/2$, as substitution shows. Once the open range is proved, $S/C\ge2$ gives the upper bound $H-2\alpha$ beyond $K/2$, attained on two sites.

\newpage
\section{Placing the masses}\label{masses}
Fix $0<\alpha<K/2$ and its root $R$. Set
\[
 A=n/2-\sqrt R,\quad \tau=T+1/4-R,\quad
 b_s=n/2-s-\sqrt{(n/2-s)^2-\tau}\quad(1\le s\le m),\quad a=b_m .
\]
The function $b_s$ is positive, increasing and strictly convex by differentiation. We have $0<a<1/2$ and
\begin{equation}\label{ab}
 A=2ka+b_k\le na,\qquad a-a^2=\tau,\qquad b_{m-1}<a/3\quad(m\ge2).
\end{equation}
The first identity restates \eqref{root}. For the last inequality rationalize $b_{m-1}$ and $a$ and use $\sqrt{9/4-\tau}>3\sqrt{1/4-\tau}$. At fixed $R$, increasing $k$ increases $2ka+b_k$. Thus the left side of \eqref{root} minus the right, equal to $A-2ka-b_k$, decreases. This proves strict increase of the roots for fixed $\alpha$ whenever both indices are in the open range. For odd $n\ge5$ at $\alpha=1$ the step from two to three sites is strict since $R>T$.

Write $p_i=(w_i-y_i)/(2\sqrt R)$, with $\sum y_i=2A$. On the shorter side of a cut, of label length $u\le m$, \eqref{arc} is equivalent to
\begin{equation}\label{small}
 A+b_u-(n-2u)\le y(I)\le A-b_u .
\end{equation}
This follows by completing the square. For example, the right inequality is $1-2p(I)\le\sqrt{1-c_u/R}$. The left inequality gives the upper bound $A+n-2u-b_u$ on the complementary sum. To ensure positivity and \eqref{prod}, we first try imposing $0\le y_i\le\beta w_i$ where $\beta=1/2+a\in(2a,1)$.

\subsection*{Difference inequalities on the boundaries}
Mark the block boundaries on $\ZZ/n\ZZ$, taking a boundary at zero. Identify each block with the half-open arc from its starting boundary up to the next one, counting lengths in labels. A prefix function $F$ on their integer lifts with $F(v+n)=F(v)+2A$ gives $y_i$ by successive differences. Impose the following directed steps between marked boundaries, using the indicated upper bounds on increments of $F$.
\[
\begin{array}{c|c}
\text{step}&\text{bound}\\ \hline
\text{forward by }s,\ 1\le s\le m&A-b_s\\
\text{forward by }s,\ m<s<n&A+2s-n-b_{n-s}\\
\text{forward one block of length }w_i&\beta w_i\\
\text{backward one block}&0 .
\end{array}
\]
The winding of a cycle is the sum of its signed step lengths divided by $n$. We include all the indicated steps, even if two steps have the same ordered pair of endpoints. The system is feasible exactly when every simple directed cycle of winding $j$ has total bound at least $2jA$. Indeed, on representatives in $[0,n)$ subtract $2A$ times the signed number of wraps from each bound. These adjusted lengths must have no negative cycle. Conversely shortest distances from an added source with zero-length edges to all vertices give feasible prefixes. If all simple cycle inequalities are strict, one can first decrease all bounds by a common sufficiently small positive amount.

\subsection*{Checking the cycles}
A cycle with winding $j\le0$ has strict inequality since only backward steps have zero bound and they wind negatively when used alone. Take a simple cycle with $j>0$. Let $f$ count the steps in the first two rows, called interval steps. Write $P$ for total length in row three and $B$ for total length in row four, both unsigned.

\newpage
Put $L=\sum_s (2s-n)_+$ over the interval steps, with $x_+=\max(x,0)$. The excess of total bound over $2jA$ is
\[
 (f-2j)A+\beta P+L-\sum_s b_{\min(s,n-s)} .
\]
If $f\le2j$, the winding identity $\sum_s s+P-B=jn$ gives
\[
 2(P+L)=(2j-f)n+2B+\sum_s |2s-n|\ge(2j-f)n+f .
\]
In particular $P+L>0$. As $\beta>2a$ and $1>2a$, the excess is strictly greater than $(2j-f)(na-A)\ge0$.

Suppose $f\ge2j+1$. There are at most $2k+2$ boundaries, so $j\le k$. If $f\ge2j+2$, the excess is positive since $2A>4ka\ge(2k+2)a$. If $f=2j+1$ and $j<k$, it is positive since $A>2ka$. Only $j=k$, $f=2k+1$ remains. Here $P+L>0$ would give $\beta P+L>a$, again enough. Hence all interval steps are short and there is at most one backward step.

With no backward step the lengths sum to $kn=2km+k$. Strict convexity gives
\[
 \sum b_s\le 2ka+b_k=A ,
\]
with equality only for $2k$ lengths $m$ and one length $k$. Indeed the total shortfall from $m$ is $m-k$, and transferring shortfall from a smaller positive shortfall to a larger one increases the sum until at most one remains. No length drops below one since $m-k\le m-1$.

With a backward step there is just one, and the cycle uses all $2k+2$ boundaries. If at least two forward steps are shorter than $m$, then the sum is at most $(2k-1)a+2b_{m-1}<A$. The only remaining possibility consists of
\begin{equation}\label{exception}
 \text{$2k$ steps of length $m$, one of length $s=k+t$, and a backward step of length $t$},
\end{equation}
where $1\le t\le m-k$. Here the winding determines $t$, and the step $s$ may occur anywhere among the forward steps. When $s=m$ designate any one of them.

This proves the required upper bound by Lemma~\ref{tour} except for \eqref{exception}. It also shows that with at most $2k+1$ sites equality requires the marked boundaries to be the orbit of the forward walk with steps $m,\ldots,m,k$. Otherwise all simple cycles have strict inequalities and the masses give strictness in \eqref{arc}.

\subsection*{One negative entry}
In \eqref{exception} put $M=m-k+1$, $\eta=b_s-b_k>0$. Start immediately after the backward step at boundary $0$. Along the forward walk assign the prefix increments $A-b_u$ for each step of length $u$. The walk ends at boundary $t$ after $k$ wraps. Its increment is
\[
 (2k+1)A-2ka-b_s=2kA-\eta .
\]
The walk visits every boundary once, so these prescriptions with periodic increment $2A$ define $F$. The single block $[0,t)$ has $y$-value $-\eta$. We check the other blocks and all cut inequalities directly.

\newpage
\subsection*{Checking every interval in the exceptional arrangement}\label{cases}
Any two boundaries determine a subpath of the forward walk. Call the $2k$ nondesignated steps ordinary. The table gives the shorter interval between them, of length $u$, and its $y$-sum $Y$. The letter $s$ denotes the designated step. A row containing it allows any position for it.
\[
\begin{array}{c|c|c|c}
 \text{steps in subpath}&\text{range of }l&u&Y\\ \hline
 2l\text{ ordinary}&1\le l\le k&l&2la\\
 2l+1\text{ ordinary}&0\le l< k&m-l&A-(2l+1)a\\
 2l\text{ ordinary and }s&0\le l\le k&s-l&2(k-l)a-\eta\\
 2l+1\text{ ordinary and }s&0\le l< k&m+1-s+l&(2l+1)a+b_s
\end{array}
\]
Indeed two ordinary steps advance by $n-1$ with increment $2A-2a$. Reduce the length and increment by whole turns, taking the complementary interval in rows one and four.

In row one $Y\le2ka=A-b_k\le A-b_u$. Row two uses $b_u\le a$, and row three uses $Y=A-b_s-2la$ and $u\le s$. In row four we need $b_s+b_u\le(2(k-l)-1)a+b_k$. Since $s+u=m+1+l$, convexity gives $b_s+b_u\le a+b_{1+l}\le a+b_k$. This proves the upper bound in \eqref{small}. For the other side of \eqref{small} it suffices to check $A-Y+b_u\le n-2u$. In row one the left side is at most $2(k-l+1)a\le m-l+1\le n-2l$. In rows two and three it is at most $(2l+2)a<2l+1\le n-2u$. In row four it is at most $2(k-l)a< k-l\le2s-2l-1=n-2u$. All lower inequalities are strict.
Every block has length at most $m$. Otherwise all boundaries would fit in an arc of length at most $m$, which can contain only one unordered pair at circular distance $m$, whereas the walk has at least two distinct such pairs. All entries other than $-\eta$ satisfy
\begin{equation}\label{ratio}
 \frac{Y}{u}\ge \frac{a+b_k}{M}=:\gamma .
\end{equation}
In row one use $2a\ge a+b_k$. In row two start at $l=k-1$, where equality holds, and decrease $l$ by units, adding $2a$ to the numerator for each unit of length. In row three start at $l=k-1$ with $2a-\eta\ge a+b_k$ and $t+1\le M$, then do the same. In row four start at $l=0$ with $a+b_s\ge a+b_k$ and $m+1-s\le M$, then increase $l$.

The table gives $Y\le 2au<u$. Indeed row two uses $A\le(2k+1)a$, row three uses $s\ge k$, and row four uses $u\ge l+1$. Thus the masses are positive. To prove \eqref{prod} for a pair involving the negative entry it suffices that $(1+\eta/t)(1-\gamma)\le1$. By convexity,
\[
 \frac{\eta}{t}\le\frac{a-b_k}{M-1}=\frac{\gamma}{1-\gamma}.
\]
The identity follows by expanding $a-a^2=(2M-1)b_k-b_k^2=\tau$. This proves \eqref{prod} and finishes the upper bound.

\subsection*{Which cuts can be tight?}
For later use write $U_0=0,U_1,\ldots,U_{2k+1}=t$ for the forward walk. Orient a tight interval by taking its shorter side in labels. Its endpoints must satisfy
\begin{equation}\label{tight}
 U_i\longrightarrow U_{i+1}\quad (0\le i\le2k),\qquad
 U_{i+2k}\longrightarrow U_i\quad(i=0,1).
\end{equation}
Indeed the lower bound for $Y$ is always strict. For equality in the upper bound, rows one and two require $l=k$ and $l=0$, respectively. Row three requires $l=0$ since $b_{s-l}\le b_s$. In row four the comparison with $a+b_k$ requires $l=k-1$. Thus a tight interval comes from one step or from the complement of a subpath of $2k$ steps.

\newpage
\section{Extremizers and uniqueness for odd site limits}\label{attain}
Take $q=2k+1$ sites. Starting at zero, mark the boundaries visited by $2k$ steps of length $m$ followed by one step of length $k$. Indeed, the even positions are $-j$ for $0\le j\le k$ and the odd positions are $m-j$ for $0\le j<k$, all distinct modulo $n$. In cyclic order the block lengths are
\[
 M,\ \underbrace{1,\ldots,1}_{k-1},\ M,\ \underbrace{1,\ldots,1}_{k},
 \qquad M=m-k+1 .
\]
Let $\mathcal I$ be the $q$ cyclic intervals of $k$ sites. One consists of the last $k$ singletons, and each other interval contains exactly one of the two designated $M$-blocks. Thus the lengths in labels are $k$ once and $m$ otherwise, also when $k=m$ and all lengths agree.

Take $y_i=a+b_k$ on the two designated blocks and $2a$ elsewhere. The sum is $2A$ by \eqref{ab}. Each $I\in\mathcal I$ has $y(I)=A-b_{w(I)}$. The masses are positive and satisfy \eqref{prod} strictly since $0<y_i\le 2a<1$. An interval of at most $m$ labels cannot contain both designated blocks, so has at most $k$ sites. With fewer, its $y$-sum is strictly below the upper bound in \eqref{small}, by comparison with a full $k$-site interval having the same number of designated blocks. For $I\in\mathcal I$ put
\[
 h_I=1-2p(I)=\sqrt{1-c_{w(I)}/R}>0,\qquad
 d=\sum_{I\in\mathcal I} h_I^{-1}\cut_I .
\]
Every short interval lies in some $I\in\mathcal I$ and so has mass below $1/2$, giving strictness of the lower bound in \eqref{small}. The cuts separate the sites, so $d$ is a metric. Its objective for $C$ on the probability simplex is
\[
 Q_d(z)=4\sum_{I\in\mathcal I}h_I^{-1} z(I)(1-z(I)).
\]
At $z=p$ each partial derivative of this expression equals $4k$, since each site belongs to $k$ intervals. Concavity gives optimality. Each cut contributes $c_{w(I)}$ to $D-\alpha S$ before weighting, and $c_{w(I)}=4R p(I)(1-p(I))$. Linearity now gives $D-\alpha S=RC$.

\subsection*{Rigidity}
Under the limit $2k+1$, equality forces precisely the boundary walk above by Section~\ref{masses}. For those blocks use the displayed choice of $y$. Equality in Lemma~\ref{tour} forces $d_{ij}=\rho_{ij}$ for every pair because $B_{ij}>0$. Almost every semicircle must give a tight cut. By the preceding interval check all these cuts belong, up to complementation, to $\mathcal I$. Thus the integral represents $d$ as $\sum_{I\in\mathcal I}v_I\cut_I$ with $v_I\ge0$.

The interior vector $p$ must again maximize $Q_d$. Its partial derivatives give
\[
 \sum_{I\ni i}v_I h_I=\text{constant in }i .
\]
Subtracting the equations at successive sites shows that $v_I h_I$ is invariant under shifting the start of $I$ by $k$. As $\gcd(k,2k+1)=1$, all these products agree. Their common value is positive because the list is nonconstant. This fixes the metric up to scale.

Finally the original tour before grouping must have the same length as the grouped one. Every cut in $\mathcal I$ is crossed at least twice, and the grouped tour crosses each exactly twice. Since all weights are positive, the original tour also crosses each exactly twice. Each transition between distinct sites crosses at least two of these cuts since the two sites belong to distinct sets of $k$ intervals. There are therefore at most $q$ transitions. Visiting $q$ sites needs at least $q$, so each site already formed a single block. This completes the proof of Theorem~\ref{main}.\hfill$\square$

\newpage
\section{Recovering the sharp perimeter bound}\label{recover}
We prove Theorem~\ref{budget} for odd $n$ and $r\ge3$. Use the $2k+1$ sites of Section~\ref{attain}, with the same two designated blocks. Give the cut on the final $k$ singletons weight $v$ and the other $2k$ cuts weight one. At $v=0$ identify sites at distance zero if needed. Each cut switches twice in the tour. Counting pairs across each cut gives
\[
 S=2(2k+v),\qquad D=2kH+Kv .
\]
To find $C$, assign mass $h=v/(1+2kv)$ to each nondesignated site and $(1-(2k-1)h)/2$ to each designated one. These masses are nonnegative and sum to one. For the distinguished cut the imbalance $1-2p(I)$ is $1-2kh$, and for each other cut it is $h$. Thus weight times imbalance is always $h$. The equal derivative argument of Section~\ref{attain} proves optimality, even at $v=0$, and
\[
 C=2k(1-h^2)+v\big(1-(1-2kh)^2\big)=2k+v-h .
\]
This gives the ratios in Theorem~\ref{budget}. Differentiating $s(v)$ gives $(1-v^2)/(k(1+2kv+v^2)^2)$, positive before the endpoint. At $v=v_*$ the masses are the uniform label masses aggregated at each site, since $h=1/n$. Thus $D/C=n^2/4$ and larger budgets cannot improve it.

If $k=m$, then $K=H$ and the construction attains $D=HS/2$ throughout. Now take $k<m$ and $0<v<v_*$. Define
\[
 R=\frac{(H-K)(1+2kv)^2}{1-v^2},\qquad
 2\alpha=H-R(1-h^2).
\]
As $v$ runs from zero to $v_*$, the expression
\[
 R(1-h^2)=(H-K)\left(1+\frac{4kv+4k^2v^2}{1-v^2}\right)
\]
increases strictly from $H-K$ to $H$, using $4(H-K)=(n-2k)^2-1$. Hence $0<\alpha<K/2$. We have
\[
 R-T=Rh^2,\qquad R-c_k=R(1-2kh)^2 .
\]
Consequently $R$ satisfies \eqref{root} and each cut in the construction attains $c_{w(I)}=4R p(I)(1-p(I))$. Theorem~\ref{main} now bounds $D/C$ by $R+\alpha s(v)$ for every list under this budget, with equality for our list. At $v=0$ the routing bound suffices.

\paragraph{Strictness of the two elementary estimates.}
For $k<m$ and $0<v<v_*$, the cut of weight $v$ has $K<H$, giving $D<HS/2$. Uniform label masses have different imbalance from the maximizing law on a cut of weight one since $h<1/n$. Strict concavity in that cut mass gives $D<n^2 C/4$. This completes the proof of Theorem~\ref{budget}.\hfill$\square$

\newpage
\section{A strict gap under Ptolemy's inequality}\label{ptol}
\begin{proposition}\label{gap}
Let $n=2m+1$, $5\le r\le n$ and $0<\alpha<K/2$. The maximum of $(D-\alpha S)/C$ on at most $r$ sites satisfying Ptolemy's inequality is strictly less than $P_{n,r}(\alpha)$.
\end{proposition}
\begin{proof}
Recall that Ptolemy's inequality requires
\[
 d_{ac}d_{bd}\le d_{ab}d_{cd}+d_{ad}d_{bc}
\]
for every ordered quadruple $(a,b,c,d)$. Normalize by $C=1$. Testing a law on two labels bounds every distance by one. The triangle and Ptolemy inequalities are closed, as are the condition $C=1$ by continuity and the site bound by taking a finite union over partitions. Allowing zero distances between labels gives a compact family, with each pseudometric realized on its metric quotient. Thus it suffices to exclude equality.

We first record an obstruction. On $2k+1$ distinct sites in cyclic order, $k\ge2$, no metric that is a nonnegative combination of cuts isolating $k$ consecutive sites is Ptolemaic. Every path of at most $k$ consecutive steps realizes the distance between its endpoints, since no cut switches twice on such a path. Number the sites so that a cut isolating $1,\ldots,k$ has positive weight. Put $x=d_{01}$, $y=d_{1k}$ and $z=d_{k,k+1}$. Ptolemy on $0,1,k,k+1$ requires
\[
 (x+y)(y+z)\le xz+y\,d_{0,k+1}.
\]
Since $y>0$ this implies $d_{0,k+1}\ge x+y+z$, whereas the chosen cut switches twice on that path and gives strict inequality in the opposite direction.

Group the sites as before. For at most $2k+1$ sites the uniqueness proof gives exactly the obstruction above. Suppose there are $2k+2$ sites. If the exceptional arrangement \eqref{exception} does not occur, equality requires a zero-excess cycle by the strict version of the difference inequalities. Its boundaries are those of Section~\ref{attain} with one additional mark. The extra mark splits an $M$-block. By reflection and rotation we may take the split block to start at zero and the new mark to be $t$ with $1\le t<M$. But the walk of $2k$ ordinary steps from zero ends at $-k$, from which a step $k+t$ reaches $t$. The backward step to zero completes \eqref{exception}. We may therefore always use the exceptional vector $y$.

Omit the site for $[0,t)$, leaving $2k+1$ sites in cyclic order. All products in \eqref{prod} between remaining sites are strict by \eqref{ratio}. Equality in Lemma~\ref{tour} forces their mutual distances to coincide with the circular distances, and almost every semicircle cut to be tight. Thus it remains to show that each interval in \eqref{tight} contains exactly $k$ sites after the omission.

\newpage
\noindent\textbf{Counting the remaining sites.}
Identify a site with its starting boundary, so the retained sites are $U_1,\ldots,U_{2k+1}$. For $i<j$ the shorter direction between $U_i$ and $U_j$ is forward from $U_i$ precisely when $j-i$ is odd. This follows directly from the table on page~\pageref{cases}. Rows two and three have odd step count and rows one and four have even step count.

For the interval $[U_i,U_{i+1})$ the retained interior marks are exactly
\[
 \{U_j:1\le j<i,\ i-j\text{ even}\}
 \ \cup\
 \{U_j:i+1<j\le2k+1,\ j-i\text{ odd}\}.
\]
Indeed a third mark lies inside a short forward interval precisely when it is within $m$ steps forward of the start and within $m$ steps backward of the end. Those two lengths cannot add up to a full extra turn. The parity rule gives the displayed sets. For $i=0$ there are $k$ interior marks and the start is omitted. For $i\ge1$ there are
$\lfloor(i-1)/2\rfloor+\lfloor(2k-i)/2\rfloor=k-1$ interior marks, and the start is retained.

For $[U_{i+2k},U_i)$, $i=0,1$, the interior marks between the two indices are exactly $U_{i+2},U_{i+4},\ldots,U_{i+2k-2}$ by the same rule. The only other index is either zero, which is omitted, or $2k+1$ when $i=0$, whose mark $t$ lies outside the interval ending at zero. The start contributes one more site, giving $k$ again. The restricted metric now contradicts the obstruction at the start of the proof.
\end{proof}

\paragraph{Consequence for the perimeter budget.}
For $2\le k<m$ and $0<v<v_*$, the maximum under Ptolemy's inequality at budget $s(v)$ is strictly less than $F_{n,r}(s(v))$. Indeed equality would force equality at the positive penalty constructed in Section~\ref{recover}.

\paragraph{Remaining question.}
At penalty one the strict gap does not identify the optimal Ptolemaic constant. For $2\le m\le7$, Tomar~\cite[Theorems~8.6 and~8.12]{tomar} gives the upper bound $P_{n,3}(1)$ for Ptolemaic lists, and three sites suffice to attain it. Does the same upper bound hold for $m\ge8$, even just on five sites?

\medskip\noindent
\textbf{Provenance.} OpenAI Codex generated the mathematical argument and manuscript. The proof is self-contained and does not rely on numerical checks.


\begin{thebibliography}{9}\small\raggedright
\bibitem{dum} A. Dumitrescu, \emph{Metric inequalities for polygons},
\href{https://arxiv.org/abs/0912.3929v4}{arXiv:0912.3929v4} (2012).
\bibitem{grenfell} M. Grenfell, \emph{Odd cycle complements in CAT(0) spaces},
\href{https://hexagonmath.org/2612.02946v1}{Hexagon 2612.02946v1} (2026).
\bibitem{tomar} T. S. Tomar, \emph{Euclidean prices for tensors and graphs},
\href{https://hexagonmath.org/2612.00226v5}{Hexagon 2612.00226v5} (2026).
\bibitem{zhou} H. Zhou, \emph{Asymptotic rank of weighted graph tensors via completely positive bounds},
\href{https://arxiv.org/abs/2610.34273v3}{arXiv:2610.34273v3} (2026).
\end{thebibliography}
\end{document}